\documentclass[11pt]{article}
\PassOptionsToPackage{hyphens}{url}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{11,95,165}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Soules' conjecture for real positive semidefinite matrices holds exactly through order five},pdfauthor={Yair Lavi}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\rank}{rank}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand*{\supplementDOI}{10.5281/zenodo.25632721}
\newcommand{\archivefile}{\texttt{soules-real-certificates-v3.zip}}
\title{Soules' conjecture for real positive semidefinite matrices\\holds exactly through order five}
\author{Yair Lavi}
\date{25 December 2026}
\ifdefined\XeTeXversion
  \newcommand{\tagrelation}[2]{\mathrel{#2}}
  \let\oldpreceq\preceq
  \let\oldsucceq\succeq
  \let\oldsucc\succ
  \renewcommand{\preceq}{\tagrelation{2AAF}{\oldpreceq}}
  \renewcommand{\succeq}{\tagrelation{2AB0}{\oldsucceq}}
  \renewcommand{\succ}{\tagrelation{227B}{\oldsucc}}
\fi
\begin{document}
\maketitle

\begin{abstract}
We prove that Soules' permanent-on-top conjecture holds for every real
positive semidefinite matrix of order $n$ exactly when $n\le5$.
For $A=(a_{ij})$, let $\Pi(A)$ have entries
$\prod_i a_{\sigma(i),\tau(i)}$ indexed by permutations $\sigma,\tau$
of $\{1,\ldots,n\}$. The conjecture asserts that its largest eigenvalue
is the permanent $\per A=\sum_\pi\prod_i a_{i,\pi(i)}$.
We prove the order-five case by exact polynomial certificates and
give an integer counterexample of order six and rank three. The same
threshold holds over the reals for Pate's conjecture on permanental
compounds, which asserts that the corresponding compressions of
$\Pi(A)$ to subsets of any fixed size have largest eigenvalue $\per A$.
We also derive a consequence for multimode photon bunching in quantum optics.
\end{abstract}

\section{Introduction}

For a positive integer $n$, write $[n]=\{1,\ldots,n\}$ and let $S_n$ be
the symmetric group on $[n]$. Permutations compose from right to left.
A complex matrix $A$ is positive semidefinite, written $A\succeq0$, if
$A=A^*$ and $z^*Az\ge0$ for every complex vector $z$. The star denotes
conjugate transpose. A real positive semidefinite matrix is therefore
real symmetric. For Hermitian matrices, $X\preceq Y$ means $Y-X\succeq0$.
For an $n\times n$ matrix $A=(a_{ij})$, set
\[
 A_\pi=\prod_{i=1}^n a_{i,\pi(i)},\qquad
 \per A=\sum_{\pi\in S_n}A_\pi.
\]
The \emph{Schur power matrix} of $A$ is the $n!\times n!$ matrix
\begin{equation}\label{eq:schur}
 \Pi(A)_{\sigma,\tau}=\prod_{i=1}^n a_{\sigma(i),\tau(i)}.
\end{equation}
If $a_{ij}=\inner{f_i}{f_j}$, this is the Gram matrix of
$f_{\sigma(1)}\otimes\cdots\otimes f_{\sigma(n)}$. Thus $\Pi(A)\succeq0$ whenever $A\succeq0$.
Every row sum is $\per(A)$, so $\per(A)$ is always an eigenvalue. Soules'
\emph{permanent-on-top conjecture} asserts
\begin{equation}\label{eq:pot}
                         \Pi(A)\preceq \per(A)I
\end{equation}
for every positive semidefinite $A$.

Soules formulated the conjecture in his 1966 doctoral dissertation
\cite[p.~3]{Soules66}. It subsequently appeared in Minc's survey
\cite[p.~249]{Minc83}. Zhang \cite[Section~3]{Zhang16} gives its history.
Bapat and Sunder proved it through order three \cite{BapatSunder86}.
Shchesnovich gave a complex rank-two counterexample of order five
\cite{Shchesnovich16}. Taking its direct sum with an identity matrix
gives counterexamples at every higher order: the permanent is unchanged,
while the original Schur power matrix appears as a principal submatrix
of the enlarged one. Thus the conjecture fails for every $n\ge5$,
leaving only $n=4$ unresolved over the complex numbers.
Liu \cite[Theorem~4.1]{Liu26} proved \eqref{eq:pot} for real positive
semidefinite matrices of order four. The author subsequently settled
the general complex case in \cite[Theorem~3.1]{Lavi26}, proving
\eqref{eq:pot} for every complex positive semidefinite matrix of order four.
Thus Soules' conjecture holds for every complex positive semidefinite
matrix of order $n$ exactly when $n\le4$.

For real matrices, Soules \cite{Soules94} proved in 1994 that if
\eqref{eq:pot} fails, then at the smallest order of failure there exists a
singular counterexample with zero row sums. Drury \cite{Drury17}
exhibited real matrices of order sixteen violating the Bapat--Sunder
Hadamard-product inequality \eqref{eq:bs-intro}, which is weaker than
\eqref{eq:pot}, thereby also disproving \eqref{eq:pot} over the reals.
More recently, Eriksson constructed real counterexamples of order
eight to \eqref{eq:pot} \cite{ErikssonPrism,ErikssonAntiprism}.
The same direct-sum construction gives real counterexamples at every
order $n\ge8$, leaving precisely orders five, six and seven unresolved.
Our main theorem settles these remaining cases: the conjecture holds
over the reals through order five and fails at every order $n\ge6$.

\begin{theorem}\label{thm:main}
For every real positive semidefinite matrix $A$ of order $n\le5$,
the largest eigenvalue of $\Pi(A)$ is $\per(A)$.
For every $n\ge6$, there is a real positive semidefinite matrix of
order $n$ for which the largest eigenvalue is strictly greater than
$\per(A)$. At order six such a matrix can be chosen with integer
entries and rank three.
\end{theorem}

Theorem~\ref{thm:main} determines the least real counterexample order for
the permanent-on-top part of Zhang's Question~5 \cite{Zhang16}.

Bapat and Sunder \cite[p.~117]{BapatSunder85} conjectured that
for any two positive semidefinite matrices $A,B$ of the same order,
\begin{equation}\label{eq:bs-intro}
        \per(A\circ B)\le \per(A)\prod_i b_{ii},
        \qquad (A\circ B)_{ij}=a_{ij}b_{ij}.
\end{equation}
Here $A\circ B$ denotes the Hadamard product. If $A$ satisfies
\eqref{eq:pot}, then the Bapat--Sunder Hadamard-product inequality
\eqref{eq:bs-intro} holds for every such $B$
(see the proof of Corollary~\ref{cor:bs}).

A second Bapat--Sunder conjecture \cite[Conjecture~3]{BapatSunder86},
the first-compound eigenvalue conjecture, asserts that $\per(A)$ is the
largest eigenvalue of the matrix with entries $a_{ij}\per(A(i\mid j))$,
where $A(i\mid j)$ denotes the matrix obtained by deleting row $i$ and
column $j$. We prove that both Bapat--Sunder inequalities hold through
order five over the reals; in the Hadamard-product inequality, the second
matrix may also be complex.

Pate's conjecture \cite[Conjecture~2]{Pate08} asserts that the corresponding
compressions of $\Pi(A)$, indexed by $k$-element subsets of $[n]$, have
largest eigenvalue $\per(A)$ for every $0\le k\le n$.
We establish the same real threshold for this conjecture as for Soules':
validity for every subset size through order five, and counterexamples
at every order $n\ge6$. Our order-six example violates the bound for
three-element subsets but satisfies it for one- and two-element subsets.
Whether either Bapat--Sunder inequality can fail over the reals at order
six remains open; see Corollaries~\ref{cor:bs}--\ref{cor:compounds}.

Soules' inequality \eqref{eq:pot} is also stronger than several
other inequalities for positive semidefinite matrices. In particular,
at each fixed order it implies the author's generalized quadratic
conjecture \cite[Proposition~1.2 and Sections~1.3--1.4]{LaviGQ}, which contains Lieb's
generalized permanental-dominance conjecture and Chollet's inequality
as special cases \cite[Propositions~2.1 and~2.2, respectively]{LaviGQ}.

We also establish a sharp threshold for multimode photon bunching in
real orthogonal interferometers. Identical photons maximize the bunching
probability among arbitrary joint internal states through five photons,
whereas counterexamples exist at every photon number $n\ge6$.

The order-five assertion is a computer-assisted theorem.
Section~\ref{sec:five} reduces it to five identities expressing
quadratic forms, after multiplication by the product of the diagonal
entries, as sums of squares. The coefficient matrices are
positive definite and have rational entries. We explain how the identities cover singular
matrices and why a multiplier is needed. Appendix~\ref{app:three}
gives a complete order-three example of the same certificate format.
Section~\ref{sec:six} gives the order-six witness and explains the
small size of its violation by a perturbation calculation.
Section~\ref{sec:consequences} derives consequences for the
Bapat--Sunder Hadamard-product and first-compound eigenvalue inequalities
and for matrices with real cycle products,
including an extension to support graphs of arbitrary order.
It also establishes sharp thresholds for Pate's conjecture on
permanental compounds and for multimode bunching with arbitrary
joint internal states.

\section{The order-five certificate}\label{sec:five}

The proof has two steps. First, the regular representation of $S_5$
replaces the $120\times120$ inequality by five small quadratic forms.
Second, multiplication by the product of the diagonal entries permits
an exact sum-of-squares identity for each form. The multiplier is
positive whenever all diagonal entries are positive. We handle a zero
diagonal entry directly.

\subsection{Representations and conventions}

A partition $\lambda\vdash n$ is a nonincreasing list of positive
integers with sum $n$. Its diagram has $\lambda_r$ cells in row $r$.
A tableau fills these cells bijectively with the elements of $[n]$.
It is standard if entries increase along rows and columns. The
tabloid $\{T\}$ of a tableau $T$ identifies all fillings that differ
from $T$ only by permutations within rows. Take the tabloids as an
orthonormal basis. A permutation $g$ replaces each label $i$ by $g(i)$,
so $g\{T\}=\{gT\}$. For the group $C_T$ of permutations preserving
each column of $T$, the polytabloid of $T$ is
\[
             e_T=\sum_{c\in C_T}\sgn(c)\{cT\},
             \qquad g e_T=e_{gT}.
\]
The span of the polytabloids of shape $\lambda$ is the Specht module
$S^\lambda$. The standard polytabloids form a basis. We order them
by placing $1,2,\ldots,n$ successively into legal cells, trying rows
from top to bottom at each step. For example, the ordered tableaux
for $(3,3)$ are
\[
 \begin{matrix}1&2&3\\4&5&6\end{matrix},\quad
 \begin{matrix}1&2&4\\3&5&6\end{matrix},\quad
 \begin{matrix}1&2&5\\3&4&6\end{matrix},\quad
 \begin{matrix}1&3&4\\2&5&6\end{matrix},\quad
 \begin{matrix}1&3&5\\2&4&6\end{matrix}.
\]
This convention fixes the coordinates in every displayed vector
and in the certificate files.

Write $d_\lambda=\dim S^\lambda$ and let $Q_\lambda$ be the Gram
matrix of this basis. The columns of $R^\lambda_g$ are the coordinates
of the images under $g$ of the ordered basis vectors. Thus
$R^\lambda_{gh}=R^\lambda_gR^\lambda_h$. Both $Q_\lambda$ and
$R^\lambda_g$ have integer entries, and
\begin{equation}\label{eq:metric}
 Q_\lambda\succ0,\qquad
 (R^\lambda_g)^TQ_\lambda R^\lambda_g=Q_\lambda.
\end{equation}
Let $N_\lambda$ be the least positive integer such that
$N_\lambda Q_\lambda^{-1}$ has integer entries.
The complexifications of the real Specht modules $S^\lambda$
form a complete set of pairwise nonisomorphic irreducible complex
representations of $S_n$. Consequently, the $S^\lambda$ give all
irreducible real representations, each occurring $d_\lambda$
times in the real regular representation
\cite[Chapters~1--2]{Sagan01}.

For a real symmetric $A$, define
\begin{equation}\label{eq:block}
 M_\lambda(A)=\sum_{g\in S_n}A_g R^\lambda_g,\qquad
 L_\lambda(A)=\per(A)I-M_\lambda(A),\qquad
 \Delta_\lambda(A,x)=x^TQ_\lambda L_\lambda(A)x.
\end{equation}
The equality $A_{g^{-1}}=A_g$ and \eqref{eq:metric} imply that
$Q_\lambda M_\lambda(A)$ is symmetric. Because
$\Pi(A)_{\sigma,\tau}=A_{\tau\sigma^{-1}}=A_{\sigma\tau^{-1}}$,
$\Pi(A)$ is the matrix of left multiplication by
$\sum_g A_g g$ on the real group algebra. The regular
representation therefore gives the similarity
\[
 \Pi(A)\ \sim\ \bigoplus_{\lambda\vdash n}
                       M_\lambda(A)^{\oplus d_\lambda}.
\]
Since $M_\lambda(A)$ is self-adjoint in the $Q_\lambda$ inner
product, its eigenvalues are at most $\per(A)$ exactly when its gap
form is nonnegative. Hence
\begin{equation}\label{eq:blocks-equivalent}
 \Pi(A)\preceq \per(A)I
 \quad\Longleftrightarrow\quad
 \Delta_\lambda(A,x)\ge0
 \quad(\lambda\vdash n,\ x\in\R^{d_\lambda}).
\end{equation}

At $n=5$ the partition $(5)$ gives a zero gap. The partition $(1^5)$
gives $\per(A)-\det A\ge0$, by the classical inequalities
$\det A\le\prod_i a_{ii}\le \per(A)$ for positive semidefinite matrices
\cite[Section 2]{Zhang16}. The remaining partitions are
\begin{equation}\label{eq:five-parts}
                  (4,1),\ (3,2),\ (3,1,1),\ (2,2,1),\ (2,1,1,1).
\end{equation}

\subsection{Constructing tensor-valued polynomial features}

The following construction applies at a general order $n$.
Write $A=F^TF$ with real columns $f_1,\ldots,f_n\in\R^n$, and set
$D(A)=\prod_i a_{ii}$. We seek a sum of squares for
$D(A)\Delta_\lambda(A,x)$. This expression is homogeneous of degree
four in each column $f_i$ and quadratic in $x$. We therefore construct
vectors of degree two in each $f_i$ and linear in $x$.

A multigraph $m$ on $[n]$ is specified by nonnegative integer edge
multiplicities $m_{ik}$ for $i\le k$. Loops are allowed and contribute
twice to a vertex degree. We use graphs of degree at most two at
every vertex and containing a nonloop edge. Define
\[
 A^{gm}=\prod_{i\le k}a_{g(i),g(k)}^{m_{ik}}.
\]
Let $w=w(m)$ be the nondecreasing word in which $i$ occurs
$2-\deg_m(i)$ times, and write $\ell=|w|$. For any word $u$ of
length $\ell$, put $f_u=f_{u_1}\otimes\cdots\otimes f_{u_\ell}$.
Write $g(w)=(g(w_1),\ldots,g(w_\ell))$. Then $A^{gm}f_{g(w)}$
has degree two in each column.

For example, when $n=3$ and the graph has edges $13$ and $23$,
its vertex degrees are $1,1,2$. Thus $w=(1,2)$, and the
corresponding elementary tensor is $a_{13}a_{23}(f_1\otimes f_2)$.
The scalar factor already contains two occurrences of $f_3$;
the free tensor supplies the missing occurrences of $f_1$ and $f_2$.

For $\mu\vdash\ell$, write $|\mu|=\ell$ and let $S_\ell$ act on
$(\R^n)^{\otimes\ell}$ by putting the factor in position $i$ into
position $\sigma(i)$. Define
\begin{equation}\label{eq:sym}
 \Sym_\mu(v\otimes e)=\frac1{\ell!}\sum_{\sigma\in S_\ell}
                         \sigma v\otimes R^\mu_\sigma e.
\end{equation}
This is an orthogonal projection because it averages a finite group
of orthogonal operators, with the metric $Q_\mu$ on $S^\mu$.

We construct the vectors by symmetrising elementary tensor products
over $S_n$. This ensures that the resulting matrix polynomials respect
simultaneous permutations of the labels and representation coordinates,
substantially reducing the number of coefficient equations.
For $\rho\vdash n$, $1\le j\le d_\rho$, $1\le t\le d_\mu$ and
$1\le c\le d_\lambda$, let $\mathbf e_j,\mathbf e_t,\mathbf e_c$
be the corresponding coordinate vectors in the ordered standard
polytabloid bases of $S^\rho,S^\mu,S^\lambda$, respectively. Set
\begin{equation}\label{eq:phi}
 \Phi^{\lambda;\mu,\rho}_{m,j,t,c}(F,x)
 =\sum_{g\in S_n} A^{gm}(x^TQ_\lambda R^\lambda_g\mathbf e_c)
 \bigl[R^\rho_g\mathbf e_j\otimes
 \Sym_\mu(f_{g(w)}\otimes\mathbf e_t)\bigr].
\end{equation}
Here $\lambda$ labels the input representation containing $x$,
$\rho$ labels the first output factor, and $\mu$ labels the
representation used in the projection on the free tensor positions.
These vectors lie in
$S^\rho\otimes(\R^n)^{\otimes\ell}\otimes S^\mu$, with the
inner product induced by $Q_\rho$, the Euclidean tensor product
and $Q_\mu$. Their inner products depend on $F$ only through its
Gram matrix $A$, as shown in Appendix~\ref{app:deterministic}.
It suffices that this family realizes the five certificate identities
below; no completeness assertion about the family is needed.

\begin{proposition}[exact certificate identities]\label{prop:cert}
Let $n=5$. For each $\lambda$ in \eqref{eq:five-parts}, there are
integer combinations $\Psi^{\mu,\rho}_\alpha$ of the vectors
\eqref{eq:phi} and symmetric positive definite rational matrices
$Z^{\mu,\rho}$ such that
\begin{equation}\label{eq:certificate}
 2N_\lambda D(A)\Delta_\lambda(A,x)
 =\sum_{\mu,\rho}\frac{|\mu|!}{n!\,2^{44}}
       \sum_{\alpha,\beta}Z^{\mu,\rho}_{\alpha\beta}
       \inner{\Psi^{\mu,\rho}_\alpha}{\Psi^{\mu,\rho}_\beta}
\end{equation}
holds as a polynomial identity in the entries of $F$ and $x$,
with $A=F^TF$. The outer sum runs over all pairs
$\mu\in\{(2),(1,1),(2,1,1)\}$, $\rho\vdash5$, with just one
exception. For $\lambda=(4,1)$ omit the pair
$(\mu,\rho)=((2),(1^5))$. The inner indices range over the rows
and columns of $Z^{\mu,\rho}$.
\end{proposition}

The table gives the number of pairs $(\mu,\rho)$ (Blocks), the
sum and maximum of the orders of the matrices $Z^{\mu,\rho}$ (Total
size and Largest), and the number of invariant coefficient equations
derived in Appendix~\ref{app:deterministic} (Equations).
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\lambda$ & $d_\lambda$ & $N_\lambda$ & Blocks & Total size & Largest & Equations\\
\midrule
$(4,1)$       &4&5 &20&194&22&266\\
$(3,2)$       &5&6 &21&442&37&351\\
$(3,1,1)$     &6&10&21&810&81&483\\
$(2,2,1)$     &5&24&21&717&60&351\\
$(2,1,1,1)$   &4&30&21&698&59&266\\
\bottomrule
\end{tabular}
\end{center}

We obtained the certificates by numerical semidefinite programming
with facial reduction. We rounded the resulting solutions to multiples
of $2^{-44}$ and corrected selected entries using exact rational
arithmetic to satisfy all coefficient equations. The verification is
independent of the numerical accuracy of the discovery process.

\begin{proof}[Computer-assisted proof of Proposition~\ref{prop:cert}]
The archive \archivefile{} specifies every coefficient in every
$\Psi$ and $Z$. For each partition, the difference of the matrix
polynomials representing the two sides of \eqref{eq:certificate}
lies in a space of dimension at most 483. Evaluation at 60 specified
integer frames is verified to be injective on this space. The two
sides agree at every frame in exact rational arithmetic, so their
difference vanishes identically. Positive definiteness is certified
by exact leading-principal-minor tests together with rigorous rounding
bounds. Appendix~\ref{app:deterministic} gives details.

The program \texttt{independent/verify.py} implements this proof
using Python, NumPy and python-flint, without a C++ compiler.
The separate program \texttt{verify\_coefficients.py} reconstructs
and checks all polynomial coefficient equations and proves positive
definiteness by exact integer elimination. Both programs verify all
five certificates. Appendix~\ref{app:run} gives the commands for
each route. Two additional programs perform supplementary sampled
modular and rational checks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} through order five]
For real $F$ and $x$, each matrix
$(\inner{\Psi_\alpha}{\Psi_\beta})_{\alpha,\beta}$ is positive
semidefinite. Its scalar product with the positive definite matrix
$Z$ is nonnegative, since it equals $\tr(Z^{1/2}KZ^{1/2})$ for that Gram
matrix $K$. Thus \eqref{eq:certificate} gives
$D(A)\Delta_\lambda(A,x)\ge0$ for every partition in
\eqref{eq:five-parts}.

If the diagonal entries of $A$ are positive, then $D(A)>0$, and
\eqref{eq:blocks-equivalent} proves the assertion. If $a_{ii}=0$,
positive semidefiniteness gives $|a_{ij}|^2\le a_{ii}a_{jj}=0$.
The corresponding row and column vanish, so $\per(A)=0$ and
$\Pi(A)=0$. This covers the remaining case, without division or a
full-rank assumption.

Finally, for a matrix $C$ of order $m$, $\Pi(C\oplus[1])$ is,
after reordering, a direct sum of $m+1$ copies of $\Pi(C)$.
Indeed, a nonzero entry requires the distinguished label $m+1$
to occur in the same position in both permutations. Each of the
$m+1$ possible positions gives a copy of \eqref{eq:schur}.
Also $\per(C\oplus[1])=\per(C)$. Repeated padding therefore deduces
all orders below five from the order-five assertion.
\end{proof}

\subsection{Why a multiplier is needed}\label{sec:multiplier}

A polynomial is a sum of squares if it is a finite sum of squares
of real polynomials. We first show that one of the gaps in
\eqref{eq:blocks-equivalent} cannot have such a representation
on its own.

\begin{proposition}\label{prop:nosos}
For every $n\ge3$, the polynomial
$\Delta_{(n-1,1)}(F^TF,x)$ is not a sum of squares in the real
entries of $F$ and $x$.
\end{proposition}

\begin{proof}
Identify a tabloid of shape $(n-1,1)$ with the coordinate vector
indexed by the entry of its singleton row. This is an isometry,
and the polytabloids become differences of coordinate vectors.
Thus we can work in the sum-zero subspace of $\R^n$ with its
Euclidean inner product and the permutation action. This linear
change of coordinates preserves sums of squares. Restrict to
$F=F_3\oplus I_{n-3}$ and to vectors $x$ supported on the first
three positions with $x_1+x_2+x_3=0$. Only permutations fixing the
last $n-3$ labels contribute, so the gap restricts to the order-three
gap for $(2,1)$.

Suppose this gap equals $\|T_x(f_1,f_2,f_3)\|^2$ for a vector of
polynomials, where the $f_i$ are the columns of $F_3$. Each entry of
$T$ is trilinear in the columns and linear in $x$. Indeed, scaling
any one of these four arguments by a variable $t$ scales the gap by
$t^2$. The highest and lowest powers in a sum of real squares have
coefficients that are themselves sums of squares, so only degree one
in that argument can occur in a nonzero entry.

If the columns are mutually orthogonal then the gap vanishes, hence
so does $T$. Fix an orthonormal basis $u,v,w$ of $\R^3$. At $(u,v,v)$
only the identity and $(23)$ contribute, giving
$\|T_x(u,v,v)\|^2=(x_2-x_3)^2$. At $(u,u,u)$ the sum of the six
permutation operators vanishes on the sum-zero subspace, giving
$\|T_x(u,u,u)\|^2=6\|x\|^2$. By linearity in $x$ and the analogous
identities for the two other placements of $u$, there are fixed unit
vectors $a,b,c$ such that
\[
 T_x(u,v,v)=(x_2-x_3)a,\quad
 T_x(v,u,v)=(x_3-x_1)b,\quad
 T_x(v,v,u)=(x_1-x_2)c.
\]
For example, the first map vanishes on the kernel of $x_2-x_3$,
so factors through that linear functional.

We claim that
\[
 T_x(u,v,v)+T_x(v,u,v)+T_x(v,v,u)=T_x(u,u,u).
\]
Suppress $x$ and let $p,q,w$ be mutually orthogonal with $\|w\|=1$. Expanding
$T(p,q+\|q\|w,q-\|q\|w)=0$ and using the vanishing of the two
mixed terms gives
\[
 T(p,q,q)=\|q\|^2T(p,w,w).
\]
Set $p=u+tv$, $q=v-tu$ and compare the coefficients of $t^2$.
This yields
\[
 T(u,u,u)-T(v,u,v)-T(v,v,u)=T(u,w,w)=T(u,v,v),
\]
as claimed. Taking $x=(2,-1,-1)$ now gives
$9\|b-c\|^2=36$, so $b=-c$. The two cyclic choices of $x$ give
$c=-a$ and $a=-b$, impossible for three unit vectors.
\end{proof}

Let $d_{\min}$ be the minimum total degree in the entries of $A$
of a polynomial $p(A)$ positive on positive semidefinite matrices of
order five with positive diagonal, such that every
$p(F^TF)\Delta_\lambda(F^TF,x)$ for $\lambda$ in \eqref{eq:five-parts}
is a sum of squares in $F,x$.

\begin{corollary}\label{cor:degree}
We have $3\le d_{\min}\le5$.
\end{corollary}

\begin{proof}
The multiplier $D$ gives the upper bound by \eqref{eq:certificate},
since a positive definite coefficient matrix factors as a real Gram
matrix. Suppose instead that $\deg p\le2$. The restriction of $p$ to
diagonal matrices is nonzero, and each of its monomials uses at most
two diagonal positions. Choose two positions containing the support
of one nonzero monomial. Setting all other diagonal entries to zero
leaves a nonzero polynomial, nonnegative on the positive quadrant by
continuity. Label the chosen positions as the last two. This
relabelling permutes the frame columns and the coordinates of the
sum-zero subspace together, preserving the sum-of-squares property.
We therefore have
\[
 p(A_0)>0,\qquad A_0=\operatorname{diag}(0,0,0,a,b)
\]
for some $a,b>0$.

Take $F=tF_3\oplus[\sqrt a]\oplus[\sqrt b]$ and restrict $x$ as in
Proposition~\ref{prop:nosos}. The first nonzero coefficient in $t$
of the multiplied $(4,1)$ gap is the coefficient of $t^6$, namely
\[
       ab\,p(A_0)\Delta_{(2,1)}(F_3^TF_3,x).
\]
The lowest nonzero coefficient of a sum of squares in $t$ is
itself a sum of squares in the remaining variables. This contradicts
Proposition~\ref{prop:nosos}.
\end{proof}

\section{A real counterexample at order six}\label{sec:six}

\begin{samepage}
\begin{proposition}\label{prop:six}
Let
\begin{equation}\label{eq:frame}
 G=\begin{pmatrix}
 36&36&36&-1&1&0\\
 1&-1&0&36&36&36\\
 -3&-3&6&-3&-3&6
 \end{pmatrix},\qquad A=G^TG.
\end{equation}
Then $A$ is real positive semidefinite of rank three,
\[
 \per(A)=170632390400000514432,
 \qquad
 \lambda_{\max}(\Pi(A))>
                \left(1+\frac1{25000000}\right)\per(A).
\]
\end{proposition}
\end{samepage}

\begin{proof}
The Gram factorization proves positive semidefiniteness. The first
three columns of $G$ have determinant $-648$, proving rank three.
For the partition $(3,3)$, the basis convention of
Section~\ref{sec:five} gives
\begin{equation}\label{eq:q33}
 Q=\begin{pmatrix}
8&4&2&2&-2\\4&8&4&4&2\\2&4&8&2&4\\2&4&2&8&4\\-2&2&4&4&8
\end{pmatrix}.
\end{equation}
Put $M=M_{(3,3)}(A)$ and let
\[
 w_0=(3,-1,-1,-1,2)^T,\qquad v=(0,0,0,1,-1)^T,\qquad W=[\,w_0\ \ v\,].
\]
The next subsection explains the choice of direction.
Direct multiplication gives $W^TQW=\operatorname{diag}(36,8)$.
Exact expansion of the 720 permutation products gives
\[
 W^TQ(M-\per(A)I)W
 =82944\begin{pmatrix}
 -348974008482&76184672209884\\
 76184672209884&-16457520639938563
 \end{pmatrix}.
\]
For $x=216w_0+v=(648,-216,-216,-215,431)^T$ we obtain
\begin{align*}
 x^TQx&=1679624,\\
 x^TQ(M-\per(A)I)x&=14310030965356311552.
\end{align*}
Thus the relative excess of the Rayleigh quotient is
\begin{equation}\label{eq:excess}
 \frac{x^TQ(M-\per(A)I)x}{\per(A)x^TQx}
   =\frac{172526414995133}{3455322363199393133347}
   >\frac1{25000000}.
\end{equation}
This block occurs in the regular representation, so the same strict
lower bound holds for the relative excess of
$\lambda_{\max}(\Pi(A))$. The program \texttt{verify\_witness.py}
checks these integers and computes $\per(A)$ by both permutation
expansion and Ryser's formula. It also verifies a negative determinant
in a compression to the twenty subsets of size three, independently
of the test vector (Appendix~\ref{app:second}).
\end{proof}

By the direct-sum identity established in Section~\ref{sec:five},
padding by $[1]$ preserves the strict violation.
Proposition~\ref{prop:six} therefore completes the proof of
Theorem~\ref{thm:main} for every $n\ge6$.

For real positive semidefinite matrices of rank at most two,
\eqref{eq:pot} holds in every order. This result is given in the
preprints of liqsweep \cite[Theorem~1.1]{RankTwo} and Eriksson
\cite{ErikssonRankTwo}. A self-contained proof also appears in
\cite[Appendix~A]{RatioGrowth}. Consequently the matrix in
\eqref{eq:frame} has both the least possible order and the least
possible rank of a real counterexample.

Soules' zero-row-sum condition \cite{Soules94} can also be realized
explicitly. Put
\[
             D=\operatorname{diag}(1,1,-2,-1,-1,2).
\]
For the all-ones vector $\mathbf1$ we have $GD\mathbf1=0$,
so the matrix $DAD$ has zero row sums.
Each permutation product acquires the same factor
$(\det D)^2=16$, so
\[
          \Pi(DAD)=16\Pi(A),\qquad \per(DAD)=16\per(A).
\]
Thus $DAD$ is an integer counterexample of order six and rank
three with zero row sums and the same relative violation.

\subsection{Why the violation is small}

The counterexample is part of an explicit family approaching two
orthogonal groups of three equal vectors. For fixed $k\in\R$, let
$A(c)=F(c)^TF(c)$, where the six columns of $F(c)$ are
\begin{equation}\label{eq:family}
 (1,b,-c),\ (1,-b,-c),\ (1,0,2c),\
 (-b,1,-c),\ (b,1,-c),\ (0,1,2c),\qquad b=kc^2.
\end{equation}
The frame $G$ in \eqref{eq:frame} is $36F(1/12)$ with $k=4$.

\begin{proposition}\label{prop:limit}
For fixed $k\in\R$, the least eigenvalue $\eta(c)$ of
$L(c)=L_{(3,3)}(A(c))$ satisfies, as $c\to0$,
\begin{equation}\label{eq:limit}
\begin{aligned}
 \eta(c)&=\per(A(c))-\lambda_{\max}(M_{(3,3)}(A(c)))\\
        &=72(27-4k^2)c^8+(8640+1152k^2+960k^4)c^{10}+O_k(c^{12}).
\end{aligned}
\end{equation}
In particular, $k^2>27/4$ gives a real permanent-on-top failure
for every sufficiently small positive $c$.
\end{proposition}

\begin{proof}
Use the inner product given by $Q$ in \eqref{eq:q33}, with norm
$\|u\|_Q^2=u^TQu$. At $c=0$, only the 36 permutations in
$S_3\times S_3$ have nonzero products, all equal to one. Direct
summation of their representation matrices gives
\[
 \sum_{g\in S_3\times S_3}R_g^{(3,3)}
       =w_0w_0^TQ=36P_w,\qquad
 w=w_0/6,\qquad P_wu=w\inner{w}{u}.
\]
Thus $L(0)=36(I-P_w)$ has a simple zero eigenvalue.

The third coordinates in \eqref{eq:family} enter the Gram matrix
quadratically, and $b=kc^2$, so $L(c)$ is a polynomial in $c^2$.
Substitution in \eqref{eq:block} gives zero for the entire coefficient
matrix of $c^2$. In particular, $L(c)=L(0)+O_k(c^4)$. The further
coefficients we need are
\begin{align}
 L(c)w_0&=-216k^2c^4v+O_k(c^6),\label{eq:v4}\\
 \frac{\inner{w_0}{L(c)w_0}}{36}
   &=(1944-288k^2+288k^4)c^8 \notag\\
   &\quad +(8640+1152k^2+960k^4)c^{10}+O_k(c^{12}),\label{eq:wv}\\
 \frac{\|L(c)w_0\|_Q^2}{36}
   &=10368k^4c^8+O_k(c^{12}).\label{eq:vv}
\end{align}
The program \texttt{verify\_limit.py} forms the 720 products in
\eqref{eq:block} over $\Q[k,c]$ modulo $c^{11}$ and checks every
coefficient through degree ten, including the vanishing degree-ten
term in \eqref{eq:vv}. For example, the degree-eight term there
follows from \eqref{eq:v4} and $\|v\|_Q^2=8$.

Split the space as $\R w\oplus w^\perp$ and write
\[
 L(c)=\begin{pmatrix}a(c)&r(c)^*\\r(c)&D(c)\end{pmatrix}
\]
with adjoints in the $Q$ inner product. We have $a(c)=O_k(c^8)$,
$r(c)=O_k(c^4)$ and $D(c)=36I+O_k(c^4)$. By continuity the least
eigenvalue $\eta(c)$ tends to zero and the other four tend to $36$.
Eliminating the second component of an eigenvector gives
\[
 \eta(c)=a(c)-r(c)^*(D(c)-\eta(c)I)^{-1}r(c).
\]
The inverse is bounded near zero, so $\eta(c)=O_k(c^8)$. The
inverse is therefore $I/36+O_k(c^4)$, and
\[
 \eta(c)=a(c)-\frac{\|r(c)\|_Q^2}{36}+O_k(c^{12}).
\]
Since $\|L(c)w\|_Q^2-\|r(c)\|_Q^2=a(c)^2=O_k(c^{16})$,
substitution of \eqref{eq:wv} and \eqref{eq:vv} gives
\eqref{eq:limit}.
\end{proof}

Normalize the eigenvector so that its projection on $\R w$ is $w_0$.
Its other component is $-6(D(c)-\eta(c)I)^{-1}r(c)$, so
\eqref{eq:v4} and $\inner{v}{w_0}=0$ give the expansion
\[
               w_0+6k^2c^4v+O_k(c^6).
\]
At $k=4$, $c=1/12$, we have $6k^2c^4=1/216$. This explains the
integer direction $216w_0+v$ in Proposition~\ref{prop:six}.

At these parameters the two displayed terms in \eqref{eq:limit}
are approximately $-6.196\cdot10^{-6}$ and $4.406\cdot10^{-6}$.
With $\per(A(c))\approx36.01069$, their sum predicts a relative
excess of about $4.969\cdot10^{-8}$. The exact Rayleigh excess
\eqref{eq:excess} is about $4.993\cdot10^{-8}$. The scaling from
$F(c)$ to $G$ cancels in this ratio. The partial cancellation
illustrates the difficulty of a numerical search. Eriksson
\cite[Section~5]{ErikssonPrism} reported finding no violation at
order six, including in the rank-three search for $(3,3)$.

\section{Consequences}\label{sec:consequences}

\subsection{The Bapat--Sunder inequalities and permanental compounds}

\begin{corollary}\label{cor:bs}
For every real positive semidefinite $A$ and every complex positive
semidefinite $B$ of the same order $n\le5$,
\begin{equation}\label{eq:bs}
                   \per(A\circ B)\le \per(A)\prod_{i=1}^n b_{ii}.
\end{equation}
\end{corollary}

\begin{proof}
From \eqref{eq:schur}, counting the $n!$ pairs $(\sigma,\tau)$
with $\tau\sigma^{-1}=\pi$ gives
\[
 \tr(\Pi(A)\Pi(B)^T)=n!\per(A\circ B),\qquad
 \tr\Pi(B)=n!\prod_i b_{ii}.
\]
The transpose $\Pi(B)^T=\overline{\Pi(B)}$ is positive
semidefinite. Hence
\[
 \per(A)\prod_i b_{ii}-\per(A\circ B)
   =\frac1{n!}\tr\bigl((\per(A)I-\Pi(A))\Pi(B)^T\bigr)\ge0
\]
by Theorem~\ref{thm:main} and the nonnegativity of the trace of a
product of two positive semidefinite matrices.
\end{proof}

The 1985 conjecture concerning the Hadamard product and the 1986
Bapat--Sunder eigenvalue conjecture \cite[Conjecture~3]{BapatSunder86}
are distinct. The latter concerns the matrix
\[
             C_1(A)_{ij}=a_{ij}\per(A(i\mid j)),
\]
where $A(i\mid j)$ deletes row $i$ and column $j$. It asserts that
$\per(A)$ is the largest eigenvalue of $C_1(A)$. Pate
\cite[Conjecture~2, p.~1100]{Pate08} extended this assertion to the
following matrices for all $k$.

For $k$-subsets $S,T\subseteq[n]$, let $A[S,T]$ denote the
corresponding submatrix and $S^c=[n]\setminus S$. Put $\per(\emptyset)=1$
for the empty matrix and define
\[
 C_k(A)_{S,T}=\per(A[S,T])\per(A[S^c,T^c])\qquad(0\le k\le n).
\]
This is the entrywise product of the $k$th permanental compound and
the complementary compound. Every row sum is $\per(A)$ by the permanent
expansion along the rows in $S$. Tran
\cite[Propositions~2.1--2.2 and Section~4]{Tran22} studied the relation to
$\Pi(A)$ and gave a complex counterexample at $n=5$, $k=2$.

Real counterexamples to Pate's conjecture were already known.
An anonymous preprint \cite[Corollary~1.2]{CompoundGrowth26}
establishes failure for every fixed $k\ge2$ at real rank three,
the least possible rank, and gives an example of order 152 for $k=2$.
The following corollary determines the least matrix order
of a real counterexample as six, attained at $k=3$.

\begin{corollary}\label{cor:compounds}
For every real positive semidefinite matrix $A$ of order $n\le5$,
\[
                    C_k(A)\preceq \per(A)I\qquad(0\le k\le n).
\]
In particular, $\per(A)$ is the largest eigenvalue of $C_1(A)$.
For every $n\ge6$ let $A_n=A_6\oplus I_{n-6}$, where $A_6$
is the matrix in \eqref{eq:frame}. For this matrix the inequality
fails exactly for $3\le k\le n-3$.
\end{corollary}

\begin{proof}
Let $\mathbf e_\sigma$ be the orthonormal coordinate vectors indexed
by permutations. The vectors
\[
 \varepsilon_S=(k!(n-k)!)^{-1/2}
                       \sum_{\sigma:\,\sigma([k])=S}\mathbf e_\sigma
\]
are orthonormal. For fixed $\sigma$ with $\sigma([k])=S$, summing
$\Pi(A)_{\sigma,\tau}$ over $\tau$ with $\tau([k])=T$ gives the two
permanents in $C_k(A)_{S,T}$ multiplied together. There are
$k!(n-k)!$ choices of $\sigma$, so
\[
        \inner{\varepsilon_S}{\Pi(A)\varepsilon_T}=C_k(A)_{S,T}.
\]
Theorem~\ref{thm:main} now gives the positive assertion by compression.

For $A_6$, Appendix~\ref{app:second} verifies that
$\per(A_6)I-C_j(A_6)$ is positive semidefinite for $j=1,2$ and has a
negative direction for $j=3$. Complementing subsets identifies $C_j$
with $C_{6-j}$ up to simultaneous permutation of rows and columns,
and $C_0=[\per(A_6)]$. Thus the only failure for $A_6$ is at $j=3$.

For $A_n$, a nonzero entry requires $S$ and $T$ to contain exactly
the same subset $U$ of the added indices, since each added row has
only its diagonal entry. Grouping by $U$ gives a direct sum of
matrices $C_{k-|U|}(A_6)$, one for each feasible $U$.
Since $\per(A_n)=\per(A_6)$, failure occurs precisely when $|U|=k-3$
is possible, that is, when $0\le k-3\le n-6$.
\end{proof}

Chalmers \cite[Theorem~1 and Section~2]{Chalmers26}
gave a real counterexample of order 32 to the
Bapat--Sunder eigenvalue inequality and noted that the
least order remained unknown.
Jiang \cite[Section~8]{Jiang26} also asked for the least order.
Corollary~\ref{cor:compounds} establishes that this order is at least
six. Together with the order-27 counterexamples of Jiang
\cite[Theorem~1.1(c)]{Jiang26} and Jung \cite[Proposition~1]{Jung26}, this places
the least order of failure between six and twenty-seven.
Our order-six counterexample to \eqref{eq:pot} satisfies the
Bapat--Sunder eigenvalue inequality.

\subsection{Matrices with real cycle products}

The support graph of a Hermitian matrix has vertices $[n]$ and an
edge $ij$ whenever $i\ne j$ and $a_{ij}\ne0$. The product along an
oriented simple cycle $i_1,\ldots,i_s,i_1$ is
$a_{i_1i_2}\cdots a_{i_si_1}$.

\begin{corollary}\label{cor:cycles}
Let $A\succeq0$ have order at most five. If every simple-cycle
product of $A$ is real, then $\Pi(A)\preceq \per(A)I$ and
\eqref{eq:bs} holds for every complex positive semidefinite $B$.
\end{corollary}

\begin{proof}
Choose a spanning tree in each connected component of the support.
A diagonal unitary congruence makes every tree entry positive real:
choose a phase at one root and then fix each new vertex phase along
its parent edge. Every nontree edge closes a simple cycle with
tree edges. Its entry is real because that cycle product is real
and all the other factors are positive. Thus the transformed
matrix is real. Diagonal unitary congruence preserves every $A_\pi$
and every entry of $\Pi(A)$, because each vertex phase occurs once
with each sign. It also preserves $\per(A\circ B)$ for fixed $B$.
Theorem~\ref{thm:main} and Corollary~\ref{cor:bs} apply.
\end{proof}

Schubr \cite[Theorems~1.6 and~1.7]{Schubr26} proved that cycles
support \eqref{eq:pot} in every order and that the property of
supporting \eqref{eq:pot} for all positive semidefinite matrices
passes from the blocks of a graph to the whole graph. His proof
also allows the phase condition of Corollary~\ref{cor:cycles} to be
imposed separately on blocks of order five. Here a block means a
maximal 2-connected subgraph, a bridge with its endpoints, or an
isolated vertex.

\begin{corollary}\label{cor:gluing}
Let $A\succeq0$ have arbitrary order. Suppose that each block of
its support graph
\begin{enumerate}
\item has at most four vertices,
\item has five vertices and every simple-cycle product within that
block is real, or
\item is a cycle of any length.
\end{enumerate}
Then $\Pi(A)\preceq \per(A)I$ and \eqref{eq:bs} holds for every complex
positive semidefinite $B$ of the same order.
\end{corollary}

\begin{proof}
We adapt the proof of \cite[Theorem~1.6]{Schubr26}.
For a matrix $M$ indexed by a set $V$ and a unitary representation
$U$ of the permutations of $V$, put
\[
              T(M)=\sum_{\pi\in S_V}M_\pi U_{\pi^{-1}}.
\]
For subsets of $V$ restrict $U$ to permutations fixing the other
labels. In the left regular representation this operator is $\Pi(M)$,
since its $(\sigma,\tau)$ entry is $M_{\tau\sigma^{-1}}$. Every
irreducible representation occurs in the regular representation, so
$T(M)\succeq0$ for $M\succeq0$, and a bound by $\per(M)I$ in the
regular representation gives the same bound in every $U$.

Induct on the number of vertices. For a single block use the complex
order-four theorem \cite[Theorem~3.1]{Lavi26} and padding for smaller
orders, Corollary~\ref{cor:cycles} for five vertices with real cycle
products, or Schubr's cycle theorem \cite[Theorem~1.7]{Schubr26}.
For disconnected support, the operators on the connected components
commute and multiply to $T(A)$, and the permanents multiply as well.

Otherwise split the graph at a cut vertex $v$ into two parts on
$V_1,V_2$, with $V_1\cap V_2=\{v\}$. The sets $U_i=V_i\setminus\{v\}$ are
nonempty and there is no edge between them.
We can write $A$ as a sum of positive semidefinite matrices $A_i$
on $V_i$, extended by zero, retaining all off-diagonal entries on
each side. Indeed, the Gram vectors on $U_1$ and $U_2$ span
orthogonal spaces. Split the vector at $v$ into its projection onto
the first space and the orthogonal remainder, using the first part
for $A_1$ and the remainder for $A_2$.

Write $B_i=A_i[U_i,U_i]$. A contributing cycle through $v$ lies
in one part, and a fixed point at $v$ contributes the sum of the
two diagonal entries. Consequently
\[
 T(A)=T(A_1)T(B_2)+T(B_1)T(A_2).
\]
The four smaller matrices inherit the hypotheses. In particular,
deleting vertices from a cycle leaves paths, and blocks of an
induced subgraph are contained in original blocks. Within each
product the two factors act on disjoint labels and commute, so
induction bounds the sum by
$(\per(A_1)\per(B_2)+\per(B_1)\per(A_2))I=\per(A)I$, where the equality follows
by taking the trivial representation in the displayed identity.
The trace argument of Corollary~\ref{cor:bs} gives \eqref{eq:bs}.
\end{proof}

For example, a real positive semidefinite matrix may have arbitrarily
many complete graphs on five vertices as blocks, joined at cut vertices.

\subsection{The sharp photon threshold for multimode bunching}\label{sec:photon}

Let a unitary matrix $U$ describe an interferometer on $m$ spatial
modes. The photon count $n$ may be smaller than $m$. One photon
enters each of $n$ distinct input modes, labelled $1,\ldots,n$.
For a prescribed set $\kappa$ of output modes, put
\begin{equation}\label{eq:H}
             H_{ij}=\sum_{r\in\kappa}\overline{U_{ri}}U_{rj}.
\end{equation}
The matrix $H$ is positive semidefinite. Each photon also has an internal
state space $\mathcal H$. The joint internal state is a density
operator $\omega\succeq0$ of trace one on $\mathcal H^{\otimes n}$.
It may be entangled. The device acts identically on all internal
states, and the detectors do not resolve them. Let $\rho_\pi$ permute these tensor factors,
putting factor $i$ into position $\pi(i)$.

The probability that every photon exits through $\kappa$ is
\begin{equation}\label{eq:photon}
              p_\kappa=\sum_{\pi\in S_n}H_\pi
                                  \tr(\omega\rho_{\pi^{-1}}).
\end{equation}
For a pure internal state $\psi$, this follows by expanding the
normalized bosonic input state
$\frac1{\sqrt{n!}}\sum_{\sigma\in S_n}
|\sigma(1),\ldots,\sigma(n)\rangle\otimes\rho_{\sigma^{-1}}\psi$.
The distinct spatial inputs make these summands orthogonal.
Applying $U$ and the projector onto $\kappa$ in every spatial
factor gives a double sum with spatial factor
$\prod_i H_{\sigma(i),\tau(i)}$ and internal factor
$\inner{\psi}{\rho_{\sigma\tau^{-1}}\psi}$.
Setting $\pi=\tau\sigma^{-1}$ gives \eqref{eq:photon}. Mixtures
follow by linearity.

For a product internal state $\psi=\bigotimes_i u_i$,
where each $u_i$ is a unit vector, let $B_{ij}=\langle u_i,u_j\rangle$.
Then
\[
 \langle\psi,\rho_{\pi^{-1}}\psi\rangle
   =\prod_i B_{i,\pi(i)},\qquad
 p_\kappa=\per(H\circ B).
\]
Thus the product-state case recovers the Bapat--Sunder
Hadamard-product expression.

Shchesnovich \cite{ShchesnovichPRL} established the connection
between multimode bunching and Soules' conjecture through the
spectrum of the Schur power matrix. Pioge, Cerf and Novo
\cite[Eq.~(51)]{Pioge26} constructed a five-photon example with
nonreal $H$ exhibiting an enhancement factor of $7/(3\sqrt5)$ over
identical photons. The author subsequently proved that this factor
is optimal over all internal states and beam-splitter settings for
their five-photon Fourier circuit
\cite[Theorem~3.1 and Section~7.1, case $q=4$, $h=1$]{LaviFourier}.

\begin{corollary}\label{cor:photon}
For $n\le5$, if $H$ in \eqref{eq:H} is real, then
$p_\kappa\le \per(H)$ for every joint internal state. Identical photons,
with internal state $u^{\otimes n}$ for a unit vector $u$, attain
$\per(H)$. In particular the bound holds for every real orthogonal
interferometer with $n\le5$ photons.

For every $n\ge6$, a real orthogonal interferometer and an internal
state in $(\C^2)^{\otimes n}$ can give $p_\kappa>\per(H)$. At six
photons, seven spatial modes and three selected outputs suffice.
\end{corollary}

\begin{proof}
For real $H$, $H_{\pi^{-1}}=H_\pi$. By Theorem~\ref{thm:main} and
the regular representation argument in Corollary~\ref{cor:gluing},
$\sum_\pi H_\pi\rho_{\pi^{-1}}\preceq \per(H)I$ for $n\le5$.
Taking its expectation in $\omega$ proves the bound. Every
permutation fixes $u^{\otimes n}$, which gives equality in
\eqref{eq:photon} for identical photons at any order.

For six photons take $G,A$ from \eqref{eq:frame}. Since
$GG^T=\operatorname{diag}(3890,3890,108)$, the rows of
\[
              \frac1{\sqrt{3890}}\,[\,G\ \ \sqrt{3782}\,\mathbf e_3\,]
\]
are orthonormal, where $\mathbf e_3$ is the third coordinate vector
in $\R^3$. Extend these rows to a real orthogonal matrix of order
seven. Occupy the first six inputs and select the first three
outputs, giving $H=A/3890$.

Identify a tabloid of shape $(3,3)$ with the binary tensor basis
vector whose ones occur precisely in the positions listed in its first
row. This is an isometry intertwining the permutation actions.
For the ordered tableaux $T_1,\ldots,T_5$ in Section~\ref{sec:five}
and the vector $x$ of Proposition~\ref{prop:six}, take the entangled
internal state
\[
        \psi=\frac{1}{\sqrt{1679624}}\sum_{j=1}^5 x_j e_{T_j}
             \ \in(\C^2)^{\otimes6}.
\]
Its squared norm is $x^TQx/1679624=1$.
Since $H=A/3890$, formula \eqref{eq:photon} gives
\[
 p_\kappa=3890^{-6}\frac{x^TQMx}{x^TQx},\qquad
 \per(H)=3890^{-6}\per(A).
\]
The common factor cancels in $p_\kappa/\per(H)$, yielding
\[
       \frac{p_\kappa}{\per(H)}-1
          =\frac{172526414995133}{3455322363199393133347}>0.
\]
The program \texttt{verify\_witness.py} also obtains this value
directly from the 720 permutations of the six binary tensor factors.

For each additional photon adjoin a separate mode mapped to itself,
include its output in $\kappa$, and tensor the internal state with a
unit vector. The new photon reaches the selected outputs with
certainty and $H$ acquires a direct summand $[1]$, so both
probabilities are unchanged.
\end{proof}

For real $H$, the rank-two theorem cited in Section~\ref{sec:six}
and the same representation argument give $p_\kappa\le \per(H)$ at
any photon count when $\rank H\le2$. Since $\rank H\le|\kappa|$,
the six-photon example uses the least possible number of selected
outputs for a real orthogonal interferometer.

\section{Open questions}

The least order of a real counterexample to the Bapat--Sunder
Hadamard-product inequality lies between six and sixteen, whereas
the corresponding interval for the Bapat--Sunder eigenvalue inequality
is six to twenty-seven. In each case the next question is whether
a counterexample already exists at order six. For the order-five
sum-of-squares proof, Corollary~\ref{cor:degree} leaves three
possibilities for the least degree of a common multiplier. Is
$d_{\min}$ equal to three, four or five?

\appendix
\section{A complete order-three example}\label{app:three}

At $n=3$ the only nontrivial block other than the determinant is
$\lambda=(2,1)$, with $Q_\lambda=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$
and $N_\lambda=3$. The following data give all seven blocks of a
certificate of the form \eqref{eq:certificate}. Their sizes sum
to twelve. They are the contents of
\texttt{real-pot-3-21.json.gz}, with the integer feature combinations
already multiplied out. This example gives all the rational coefficients.

Use four graphs. The graph $m_1$ has two copies of edge $23$,
$m_2$ has edges $13$ and $23$, $m_3$ has edge $13$ and a loop at
$2$, and $m_4$ has a single edge $23$. Their words are,
respectively, $(1,1)$, $(1,2)$, $(1,3)$, and $(1,1,2,3)$.
Within each block below write
$[q;j,t,c]=\Phi^{(2,1);\mu,\rho}_{m_q,j,t,c}$, with one-based
indices as in \eqref{eq:phi}. The ordered entries of $\Psi$ and
the corresponding $Z$ are as follows.

\paragraph{Block 1: $\mu=(2)$, $\rho=(3)$.}
\begin{align*}
\Psi_{1}&=2[2;1,1,1]-[2;1,1,2]
\end{align*}
\[
Z=\begin{pmatrix}
4328002452391
\end{pmatrix}.
\]

\paragraph{Block 2: $\mu=(2)$, $\rho=(2,1)$.}
\begin{align*}
\Psi_{1}&=[1;1,1,1]-[1;1,1,2]-[1;2,1,1]+[1;2,1,2]\\
\Psi_{2}&=-[2;2,1,2]-[3;1,1,1]\\
\Psi_{3}&=2[2;1,1,1]-[2;1,1,2]-[2;2,1,1]+[2;2,1,2]\\
&\quad{}-[3;1,1,1]
\end{align*}
\[
Z=\begin{pmatrix}
34717959287663&-\frac{31496866995799}{6}&-\frac{20920095471521}{6}\\[4pt]
-\frac{31496866995799}{6}&1163851257906&421066277444\\[4pt]
-\frac{20920095471521}{6}&421066277444&1062912750378
\end{pmatrix}.
\]

\paragraph{Block 3: $\mu=(2)$, $\rho=(1,1,1)$.}
\begin{align*}
\Psi_{1}&=-[1;1,1,1]+[1;1,1,2]\\
\Psi_{2}&=-[2;1,1,2]+[3;1,1,1]
\end{align*}
\[
Z=\begin{pmatrix}
323711467132&103983236657\\
103983236657&274809449235
\end{pmatrix}.
\]

\paragraph{Block 4: $\mu=(1,1)$, $\rho=(3)$.}
\begin{align*}
\Psi_{1}&=[2;1,1,2]\\
\Psi_{2}&=[3;1,1,1]
\end{align*}
\[
Z=\begin{pmatrix}
\frac{117400888138207}{6}&\frac{2169899105231}{6}\\[4pt]
\frac{2169899105231}{6}&15308143889803
\end{pmatrix}.
\]

\paragraph{Block 5: $\mu=(1,1)$, $\rho=(2,1)$.}
\begin{align*}
\Psi_{1}&=2[2;1,1,2]-[2;2,1,2]-[3;1,1,1]+2[3;2,1,1]\\
\Psi_{2}&=-[2;1,1,2]-3[2;2,1,1]+2[2;2,1,2]
\end{align*}
\[
Z=\begin{pmatrix}
\frac{23996060491244}{3}&\frac{26073184172183}{18}\\[4pt]
\frac{26073184172183}{18}&1216837619613
\end{pmatrix}.
\]

\paragraph{Block 6: $\mu=(2,1,1)$, $\rho=(3)$.}
\begin{align*}
\Psi_{1}&=2[4;1,1,1]-2[4;1,1,2]-[4;1,2,1]+[4;1,2,2]\\
&\quad{}+[4;1,3,1]-[4;1,3,2]
\end{align*}
\[
Z=\begin{pmatrix}
424753452300
\end{pmatrix}.
\]

\paragraph{Block 7: $\mu=(2,1,1)$, $\rho=(2,1)$.}
\begin{align*}
\Psi_{1}&=-2[4;1,1,1]+2[4;1,1,2]+[4;1,2,1]-[4;1,2,2]\\
&\quad{}-[4;1,3,1]+[4;1,3,2]-2[4;2,1,1]+2[4;2,1,2]\\
&\quad{}+[4;2,2,1]-[4;2,2,2]-[4;2,3,1]+[4;2,3,2]
\end{align*}
\[
Z=\begin{pmatrix}
53908251874
\end{pmatrix}.
\]

For these data, \eqref{eq:certificate} reads
\[
 6a_{11}a_{22}a_{33}\,\Delta_{(2,1)}(A,x)
   =\sum_{\mu,\rho}\frac{|\mu|!}{6\cdot 2^{44}}
                         \sum_{\alpha,\beta}Z_{\alpha\beta}
                         \inner{\Psi_\alpha}{\Psi_\beta}.
\]
The same deterministic verifier checks its eleven invariant
coefficient equations and the positive definiteness of all seven
matrices. Certificates for the three order-four blocks
$(3,1)$, $(2,2)$ and $(2,1,1)$ are included as further controls.

\section{Certificate format and reproduction}\label{app:verification}

\ifx\supplementDOI\empty
The supplementary archive is \archivefile. The Zenodo DOI is pending.
\else
The supplement, \archivefile, is archived together with this paper
on Zenodo at \href{https://doi.org/\supplementDOI}{https://doi.org/\supplementDOI}.
\fi

\subsection{Rational data and deterministic verification}\label{app:deterministic}

The supplement is self-contained. Each gzip-compressed JSON file
records the order, the partition $\lambda$, $N_\lambda$ under
the key \texttt{Qden}, the scale exponent $44$, and the edge order
$11,12,\ldots,1n,22,\ldots,nn$. A block records $\mu,\rho$,
the graph multiplicities, a list of raw integer combinations
of \eqref{eq:phi}, an integer matrix $W$, and the upper triangle
of $Z$. A raw feature consists of a graph index and tuples
$(j,t,c,v)$, meaning $v\Phi_{m,j,t,c}$. If $V_\beta$ denotes the sum
of these terms for raw feature $\beta$, the columns of $W$ give
$\Psi_\alpha=\sum_\beta W_{\beta\alpha}V_\beta$. File indices are
zero-based. Mathematical indices in this paper are one-based.
Rational numbers are integer strings or strings
\texttt{numerator/denominator}.

\paragraph{Polynomial structure.}
After taking tensor inner products, both sides of
\eqref{eq:certificate} are polynomials in the independent
symmetric entries $a_{ij}$ and in $x$. Indeed, for words $u,v$
of length $\ell$ the inner product of two projected tensors is
\begin{equation}\label{eq:contraction}
 \inner{\Sym_\mu(f_u\otimes\mathbf e_t)}
        {\Sym_\mu(f_v\otimes\mathbf e_{t'})}
  =\frac1{\ell!}\sum_{\sigma\in S_\ell}
      \left(\prod_{r=1}^\ell a_{u_r,v_{\sigma^{-1}(r)}}\right)
      (Q_\mu R^\mu_\sigma)_{t,t'}.
\end{equation}
This follows from the self-adjoint idempotence of \eqref{eq:sym}.
It eliminates the frame variables from the coefficient check.

Write either side of \eqref{eq:certificate} as $x^TK(A)x$ with
$K(A)$ symmetric. Each monomial in $K$ has degree four at each
vertex, counting a diagonal exponent twice. For $h\in S_n$, put
$A^h_{ij}=a_{h(i),h(j)}$ and let $F^h$ have columns $f_{h(i)}$.
Writing $R_h=R_h^\lambda$, the covariance law is
\begin{equation}\label{eq:covariance}
                  K(A^h)=R_h^TK(A)R_h.
\end{equation}
On the left of \eqref{eq:certificate} this follows from
$M_\lambda(A^h)=R_h^{-1}M_\lambda(A)R_h$ and \eqref{eq:metric}.
On the right, reindexing \eqref{eq:phi} by $g\mapsto hg$ gives
\[
 \Phi(F^h,x)=\bigl((R^\rho_h)^{-1}\otimes I\bigr)
                  \Phi(F,R_hx).
\]
The first factor preserves the $Q_\rho$ metric, so taking inner
products proves \eqref{eq:covariance}. These polynomial identities
hold for arbitrary symmetric $A$ since they hold on the open cone of
positive definite matrices.

\paragraph{Counting equations.}
Let $\mathcal V_\lambda$ be the space of symmetric matrix polynomials
with the stated degrees and covariance. Write $f(h)$ for the number of
allowed monomials fixed by $h$ and $\chi_\lambda(h)=\tr R_h$.
Averaging $K(A)\mapsto R_h^{-T}K(A^h)R_h^{-1}$ over $S_n$ projects
onto $\mathcal V_\lambda$. Here $R_h^{-T}=(R_h^{-1})^T$.
The monomial action has trace $f(h)$. The action on symmetric
matrices has trace
$(\chi_\lambda(h)^2+\chi_\lambda(h^2))/2$, obtained by summing the
pairwise products of the eigenvalues of $R_h^{-1}$ with repetition
over unordered pairs. We used that $h$ and $h^{-1}$ are conjugate.
Taking the trace of the projection gives
\[
 \dim\mathcal V_\lambda=
 \frac{1}{2n!}\sum_{h\in S_n} f(h)
             \bigl(\chi_\lambda(h)^2+\chi_\lambda(h^2)\bigr).
\]
For $n=5$, enumerating the edge multiplicities with degree four
at each vertex gives 2021 monomials in 56 orbits, with fixed counts
\[
\begin{array}{c|rrrrrrr}
\text{cycle type}&1^5&2\,1^3&2^2\,1&3\,1^2&3\,2&4\,1&5\\ \hline
f(h)&2021&179&137&11&11&9&6
\end{array}
\]
The dimensions in the order of \eqref{eq:five-parts} are therefore
$266,351,483,351,266$.

\paragraph{Direct coefficient verification.}
For each monomial orbit representative the coefficient matrix must be
fixed by its stabilizer. Averaging elementary symmetric matrices over
that stabilizer spans precisely its fixed space. The verifier selects
an integral basis over $\Q$ from these averages after clearing
denominators. Checking all coordinates at the representative checks
its entire orbit by \eqref{eq:covariance}.
This method uses the coefficient constructor that produced the
certificate equations.

The coefficient kernel accumulates integers in binary double
precision. A second accumulation with absolute values bounds
the contributing partial sums below $2^{53}$, where integers
are represented exactly. The subsequent changes of integer
basis are bounded below the signed 64-bit limit. All final
coefficient equations use arbitrary-precision integers after
clearing denominators. The replay also requires the regenerated
raw features to agree entry for entry with the saved file.

For positive definiteness, if $Z$ has size $s$, form
$B_{ij}=\lfloor2^{12}Z_{ij}\rfloor$. Symmetry is preserved and
the error has operator norm at most $s$. Thus
$2^{12}Z\succeq B-sI$. Fraction-free elimination verifies
that every leading principal minor of $B-sI$ is positive.
Sylvester's criterion proves $Z\succ0$ in exact arithmetic.

\paragraph{Independent deterministic verification.}
The second method uses the defining tensors in \eqref{eq:phi}.
For each monomial orbit representative $m$ and each symmetric matrix
unit $E$ (with both entries for an off-diagonal pair), form
\[
     T_{m,E}(A)=\sum_{g\in S_n} m(A^g)\,R_g^{-T} E R_g^{-1}.
\]
These are unnormalized averages of elementary matrix polynomials and
span $\mathcal V_\lambda$. Using one representative suffices because
replacing $m$ by another element of its orbit just changes the
symmetric matrix being averaged.

For each order-five certificate take 60 integer frames with entries
in $\{-2,-1,0,1,2\}$. The program fixes the frames by a seed and
concatenates the upper triangles of $T_{m,E}(F^TF)$ at these frames
into one row for each $(m,E)$. In every case the resulting integer
matrix has rank $\dim\mathcal V_\lambda$ modulo $2^{31}-1$.
A minor nonzero modulo this prime is nonzero over $\Q$. Since the
dimension is also an upper bound on the rational rank, evaluation
at these frames is injective on $\mathcal V_\lambda$.
The program then verifies the two sides of \eqref{eq:certificate}
as entire quadratic forms in $x$ by exact rational evaluation at
every frame. Their difference must vanish identically. This argument
depends on the computed rank and requires no probability estimate.

The tensor contractions use bounded integer operations, with a check
on absolute partial sums before using binary double precision for
the tensor Gram products. Large products use arbitrary-precision
integers after denominators are cleared. An independent leading-minor
test uses the same rounding argument as above with scale $2^{20}$.
The order-three and order-four controls use 12 and 30 frames per
certificate, respectively.

\subsection{Running the supplement}\label{app:run}

The archive contains the nine certificates, checking scripts, the
coefficient kernel, a dependency list, a SHA-256 manifest and a README.
Both deterministic checks require Python, NumPy and python-flint.
The coefficient method also needs a C++ compiler with OpenMP.
No semidefinite optimization package is required. From the extracted
directory, first check the files and set the thread limits:
\begin{samepage}
\begin{verbatim}
export OMP_NUM_THREADS=1 OPENBLAS_NUM_THREADS=1
export MKL_NUM_THREADS=1 NUMEXPR_NUM_THREADS=1
sha256sum -c SHA256SUMS
\end{verbatim}
\end{samepage}
The independent deterministic proof needs no compiler:
\begin{samepage}
\begin{verbatim}
python independent/verify.py
python verify_witness.py
python verify_limit.py
\end{verbatim}
\end{samepage}
For the separate coefficient proof, compile the kernel and run:
\begin{samepage}
\begin{verbatim}
g++ -O2 -fopenmp -shared -fPIC -o coefficient_support/libkreal.so \
    coefficient_support/kreal.cpp
python verify_coefficients.py certificates/real-pot-*.json.gz \
    --receipts coefficient-receipts --resume
\end{verbatim}
\end{samepage}
A completed coefficient receipt is reused only when the certificate,
source and kernel digests match. For additional sampled checks, run
\begin{samepage}
\begin{verbatim}
python verify_real_pot.py certificates/real-pot-5-*.json.gz \
    --tests=6 --control
for f in certificates/real-pot-5-*.json.gz; do
    python audit_exact.py "$f" 2
done
\end{verbatim}
\end{samepage}
The first program performs modular evaluations and exact
definiteness checks. The second performs rational evaluations and
checks definiteness with rigorous ball arithmetic.

\subsection{Exact checks of the permanental compounds}\label{app:second}

For $A$ in \eqref{eq:frame}, put $N_k=\per(A)I-C_k(A)$ in the
lexicographic order on $k$-subsets of $[6]$. The program
\texttt{verify\_witness.py} computes each entry by permutation sums.
For $k=1,2$ it verifies in integer arithmetic that all proper leading
principal minors are positive (five for $N_1$ and fourteen for $N_2$).
Thus the principal submatrix obtained by deleting the last row and
column is positive definite. Since $N_k\mathbf1=0$, subtracting the
last coordinate times $\mathbf1$ from any vector leaves its quadratic
form unchanged and sets the last coordinate to zero. Hence
$N_1,N_2\succeq0$.

For $k=3$, write $N=N_3$. Let $J$ have rows and columns indexed
by the twenty triples, with entry one when $|S\cap T|=2$ and zero
otherwise. The program forms $E=-(J-9I)(J-3I)(J+I)$ and takes
the first five linearly independent columns of $E$ as a matrix $B$.
It verifies
\[
 \det(B^TNB)<0,\qquad E^2=144E,\qquad \tr E=720,\qquad EN=NE.
\]
The negative determinant alone proves that $N$ is not positive
semidefinite, independently confirming the strict violation.
The other identities show that $E/144$ is an orthogonal projection
of rank five commuting with $N$. Its range is therefore a
five-dimensional $N$-invariant subspace on which the violation occurs.

\section*{Acknowledgments}
The proofs in this paper were developed by OpenAI's GPT models (Sol and Astra) and Anthropic models (Opus and Fable) under the author's guidance. The author has reviewed the resulting proof arguments. The author takes full responsibility for the contents of this paper.

\end{document}